\documentclass[11pt]{article}

\pdftrailerid{} 
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,hmargin=1in,top=.88in,bottom=.9in]{geometry}
\usepackage{xcolor,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=6pt]{caption}
\definecolor{ink}{RGB}{30,65,92}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Iterated logarithms in local spectral moments on degree-three trees},pdfauthor={Mark Gladden - Astra models},pdfsubject={Local spectral moments and integrated tails at fixed tree depth},pdfkeywords={rooted trees; connected edge words; local spectral moments; normalized trace; integrated spectral tails}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ad}{\operatorname{ad}}

\newcommand{\av}{\mathrm{tr}}
\newcommand{\vac}{\mathrm{vac}}
\newcommand{\spect}{\operatorname{spec}}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\Li}{\mathcal L}
\newcommand{\W}{W_{G,o}}

\newcommand{\microhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Iterated logarithms in local spectral moments on degree-three trees}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider the spectral measure of a spin flip at the root of a tree. For each fixed integer $d\ge1$, we construct an infinite tree of degree at most three on which the $2n$th moment has $2n$th root of order $n/\log^{\circ d}n$. One two-qubit interaction, used on every edge at every depth, gives this scale for both absorption from its gapped product vacuum and the normalized infinite-temperature spectrum of the flip. For either measure, the negative logarithm of the mass beyond absolute energy $E$ is of order $E\log^{\circ d}E$. On any connected simple rooted graph of bounded degree with at least two vertices, positive activation paths and a count of accessible Pauli strings compare both moment norms with the number of admissible edge words at the same order, up to exponential factors independent of volume. On the specified trees a subtree hook product bounds the word count from below and higher-order Bell numbers bound it from above. The infinite-volume measures are obtained at fixed moment order before taking either asymptotic limit; the comparison constants may depend on $d$.
\end{abstract}

\section{What a spin flip sees at the root}

Start with a ray. To grow a segment from its endpoint one must discover its
edges in a prescribed order, but one may revisit any edge already discovered.
The resulting words are counted by the ordinary Bell numbers. Now attach a
new ray at each vertex of the original ray. The teeth can grow in many
different orders, and the root moment scale changes from $n/\log n$ to
$n/\log\log n$. Replacing each tooth by this comb repeats the change. The
maximal degree never exceeds three. The spin flip and its two-site interaction
will also be kept fixed.

To state the result, let $D_d$ be a rooted tree whose root has type $d$. A
type-$1$ vertex has one type-$1$ child. A vertex of type $k>1$ has one child
of type $k$ and one of type $k-1$. Depth $d$ counts the levels of this
recursive rule, not the graph distance from the root. Figure~\ref{fig:trees}
shows the first three trees at the same radius. Write
$L_d(x)=\log^{\circ d}x$ for sufficiently large $x$ and let $\asymp_d$ denote
two-sided comparison up to positive constants at fixed $d$. Put a qubit at each vertex.
Write $X$ for the Pauli flip and $p=\ket{1}\langle 1\rvert$ for the occupied
state projector. The Hamiltonian used throughout is the sum of copies of
\begin{equation}
 K_{uv}=p_u(2I+X_v)+p_v(2I+X_u).
 \label{eq:K}
\end{equation}
There are two local spectral probability measures of interest. In a finite
volume, $\nu_{\vac}$ is the energy distribution in $X_o\Omega$ for the
all-zero vacuum $\Omega$. The measure $\nu_{\av}$ is the spectral measure
of the commutator operator $B\mapsto [H,B]$ in the unit vector $X_o$
for the \emph{normalized} trace inner product. In an energy eigenbasis
it assigns $2^{-|V|}|\langle a|X_o|b\rangle|^2$ to the difference $E_a-E_b$
for each ordered pair. It is symmetric, whereas $\nu_{\vac}$ is supported
on the nonnegative half-line. Section~\ref{sec:limit} constructs both measures
on infinite graphs.

\begin{figure}[tbp]
\centering
\includegraphics[width=.88\linewidth]{figures/tree-balls.pdf}
\caption{Radius-four balls about the root of $D_1,D_2,D_3$ (left to right).
The root is at the top; each row is one edge farther away. Type $1$ continues
as a ray. At higher types, one child keeps the parent type and the other
drops by one. The bottom row is the cut at radius four, not a set of leaves
of the infinite tree.}
\label{fig:trees}
\end{figure}

\par\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Fixed-depth hierarchy]\label{th:hierarchy}
For each integer $d\ge1$ take the infinite tree $D_d$ and the interaction
\eqref{eq:K}. In the vacuum representation, the Hamiltonian has a unique ground
vector, the product vacuum, and spectral gap at least one. For either $\nu=\nu_{\vac}$ or $\nu_{\av}$, set
$m_{2n}=\int |\lambda|^{2n}\,d\nu(\lambda)$. Then
\begin{align}
 m_{2n}^{1/(2n)} &\asymp_d n/L_d(n) &&(n\to\infty),\label{eq:mainmoment}\\
 -\log \nu\bigl(\{|\lambda|\ge E\}\bigr)
        &\asymp_d E L_d(E) &&(E\to\infty). \label{eq:maintail}
\end{align}
The two limits concern the infinite-volume measures, obtained with local
moment order fixed first. Neither the constants nor the thresholds are
asserted to be uniform in $d$.
\end{theorem}
\end{minipage}\par\medskip

The method separates a geometric problem from a spin calculation.
Section~\ref{sec:graph} relates iterated commutators on any bounded-degree
graph to ordered lists of edges reachable from the root. The standard word
count bounds every bounded edge interaction from above. For \eqref{eq:K},
one path per word contributes with positive weight. A count of the available
Pauli strings recovers this weight in the normalized trace.
Section~\ref{sec:count} computes the scale of the geometric count on $D_d$.
The upper bound uses an enlarged tree. For the lower bound we stay on $D_d$
and find a single finite subtree with sufficiently many construction orders.
Section~\ref{sec:tail} recovers the integrated tail from matching moments.

\microhead{Relation to earlier work}
Avdoshkin and Dymarsky \cite[Sec.~II, Eqs.~(7)--(14)]{AD} derive the
connected-word bound and its Stirling transform. Bouch
\cite[Secs.~V--VII]{Bouch} constructs nested trees and uses the rooted-tree
history formula and common signs to obtain finite imaginary-time singularities
in a lattice example. His Eq.~(5.4) already identifies a double-logarithmic
upper scale conditional on a history estimate; it is not a matching bound
for the infinite comb here. Tasaki \cite[Thm.~1.1]{Tasaki} gives an
all-sizes construction on the square lattice. Under the rotation correspondence
for recursive trees \cite[Fig.~2]{FHN}, the first-use histories on $D_d$
are counted by bounded-height increasing trees; Chen and Ma's lower bound
\cite[Lemma~2.4]{ChenMa} thus also reaches the distinct-history scale.
It does not specify the individual small-hook subtrees constructed below.

Cao \cite[Secs.~III--IV]{Cao} gives positive-path and branching-history
lower bounds for tracial moments of Ising models. His East--West quench
\cite[Eq.~(4)]{CaoQ} uses the same facilitating term and local seed.
In fact the \emph{whole} bond \eqref{eq:K}, not only its flip term, is a
special case of the tilted Fredrickson--Andersen interaction
\cite[Eq.~(A9)]{Elmatad}. On the chain, Eq.~(5) of Ba\~nuls and Garrahan
\cite{BG} gives it at $c=1/2$, $s=\log 2$, after multiplying by four
and conjugating by on-site $Z$ matrices. Summing the same bond over a
graph is the direct extension. The Hamiltonian itself is not the new
ingredient. An exponential bound on the number
of different commutator terms in a chain appears in Wei{\ss}e, Gerstner and
Sirker \cite[Eq.~(III.15)]{WGS}. For the relation between local perturbations
and high-energy probabilities, see Arad, Kuwahara and Landau \cite{AKL}.
Here the graph is arbitrary in the realization step: one fixed interaction
bounds the \emph{same-order} word count from below on every such graph, in
both spectral measures. The hierarchy then uses a particular family of
degree-three graphs; the tree hook formula and higher-order Bell estimates
are inputs to that construction.

\section{Realizing connected words on a graph}\label{sec:graph}

Let $G=(V,\mathcal E)$ be a finite or countably infinite connected simple
graph with $\Delta=\sup_v\deg v<\infty$ and $|V|\ge2$. Fix $o\in V$. Begin
with $S_0=\{o\}$. An ordered word $(e_1,\ldots,e_n)$ in $\mathcal E$ is
admissible when $e_i\cap S_{i-1}\ne\varnothing$ and
$S_i=S_{i-1}\cup e_i$ at each step. Repeated edges and new edges between
already reached vertices both count. Put $\W(0)=1$, and let $\W(n)$ count
length-$n$ admissible words. For an interaction $h_e=h_e^*$ supported on
$e$ with $\|h_e\|\le J$, write $\delta B=\sum_e[h_e,B]$ on local
observables. In finite volume this is $\ad_H$ for $H=\sum_e h_e$.
If $A$ acts at $o$, then
\begin{equation}
 \|\delta^n A\|\le (2J)^n \W(n)\|A\|,
 \qquad \W(n)\le\Delta^n n!.
 \label{eq:upper}
\end{equation}
Indeed each nonzero nested commutator uses an admissible word from
innermost edge outward, with norm bounded by $(2J)^n\|A\|$.
After $i$ steps there are at most $i+1$ vertices and at most
$\Delta(i+1)$ incident edges. This proves both inequalities and makes
each fixed-order expression local to the ball $B(o,n)$.

\begin{theorem}[A common witness]\label{th:witness}
Let $H_*$ denote the interaction \eqref{eq:K} on $G$, let $\delta_*$
be its commutator and put $s_o=X_o\Omega$. For every $n\ge1$,
\begin{align}
 (\sqrt{2}\Delta)^{-n}\W(n)
 &\le \|H_*^n s_o\| \le \|\delta_*^n X_o\|
          \le 12^n\W(n),\label{eq:vacbound}\\
 \frac{\W(n)}{2(\sqrt{8}\Delta)^n}
 &\le \|\delta_*^n X_o\|_{2,\av}
          \le \|\delta_*^n X_o\|. \label{eq:hsbound}
\end{align}
Here $\|B\|_{2,\av}^2=\tau(B^*B)$, with $\tau$ the normalized tensor
trace. In infinite volume $H_*$ acting on $s_o$ is understood in the
vacuum representation of Section~\ref{sec:limit}. The interaction has
a unique ground vector and gap at least one in finite volume and in that
representation.
\end{theorem}

\begin{proof}
We work locally, or first in a connected finite graph. In the
two-spin basis, $K$ has a zero vacuum row and column and nonvacuum block
in the order $\ket{10},\ket{01},\ket{11}$ given by
\[
 \begin{pmatrix}2&0&1\\0&2&1\\1&1&4\end{pmatrix}.
\]
All entries are nonnegative. Since $2I+X\ge I$ and the other-site
projector commutes with it, $K_{uv}\ge p_u+p_v$, while $\|K_{uv}\|\le6$.
Thus
\begin{equation}
 H_*\Omega=0,\qquad H_*\ge\sum_v\deg(v)p_v\ge N:=\sum_v p_v
       \ge I-\ket{\Omega}\langle\Omega\rvert . \label{eq:gap}
\end{equation}
This gives the finite-volume gap and implies
$(\delta_*^n X_o)\Omega=H_*^n s_o$ by repeated commutation.

Expand $H_*^n s_o$ in the computational basis and in ordered products of
edge terms. From every admissible word retain one trajectory. At an edge
with one occupied endpoint, use the unit off-diagonal entry to occupy
the other endpoint. At an edge with two occupied endpoints, keep the
state and take the positive diagonal entry. After $i$ steps the occupied
set equals $S_i$. Every selected path has weight at least one. Repeated
edges and cycles cause no ambiguity: two words with the same sequence of
basis states still label two summands. Positivity permits us to discard all
other summands. With $w_S$ the number of selected words ending at $S$,
the vector is entrywise at least $\sum_S w_S\ket S$, with
$\sum_S w_S=\W(n)$.

Every final $S$ is a connected set containing $o$ with $k+1\le n+1$
vertices. Choose deterministically a spanning tree of each such set and
an order for its depth-first traversal. The walk of length $2k$ recovers
the set of visited vertices, so the number of these sets is at most
$\Delta^{2k}$. The number over all sizes is bounded by
$\sum_{k=0}^n\Delta^{2k}\le(1+\Delta^2)^n\le(2\Delta^2)^n$.
Cauchy--Schwarz on $(w_S)$ proves the first inequality of
\eqref{eq:vacbound}. The remaining upper estimates follow by acting on
the unit vacuum and by \eqref{eq:upper}.

For the trace estimate, write $B=\delta_*^n X_o=\sum_P b_P P$ in
Hermitian tensor Pauli strings $P$, orthonormal for the normalized trace.
Let $Q_n$ count all Pauli strings supported inside at least one connected
set of at most $n+1$ vertices containing $o$. This count is independent of
the interaction: each nonzero word is supported in such a set, though
its support need not be connected or contain $o$. Counting containers gives
\begin{equation}
 Q_n\le\sum_{k=0}^n 4^{k+1}\Delta^{2k}
       \le 4(8\Delta^2)^n. \label{eq:spar}
\end{equation}
In the
computational basis each $P\Omega$ has vector $\ell^1$ norm one. Therefore
\[
 \W(n)\le \|B\Omega\|_{\ell^1}\le\sum_P|b_P|
 \le\sqrt{Q_n}\Bigl(\sum_P|b_P|^2\Bigr)^{1/2}
 =\sqrt{Q_n}\,\|B\|_{2,\av}.
\]
No dimension of a Hilbert space enters except through the string count.
Using a single vacuum column directly in the normalized trace would instead
lose a factor depending on the whole system size. This proves
\eqref{eq:hsbound}. Section~\ref{sec:limit} justifies the infinite-volume
operator and gap.
\end{proof}

\section{The order of the limits}\label{sec:limit}

\microhead{Vacuum Hilbert space}
Take the incomplete tensor product with reference state $\Omega$.
The vectors $\ket S$ indexed by finite occupied sets $S$ form an
orthonormal basis. On their algebraic span define $H_0=\sum_e K_e$.
Only edges incident on $S$ act nontrivially on $\ket S$, so the sum is
locally finite, symmetric and preserves this span. A word contributing to
$H_0^n\ket S$ touches at most $m+i$ sites after $i$ factors, counting the
initial sites, where $m=|S|\ge1$. At step $i+1$ there are at most
$\Delta(m+i)$ possible edges and each term has norm at most six. Hence
\begin{equation}
 \|H_0^n\ket S\|\le (6\Delta)^n\frac{(m+n-1)!}{(m-1)!}.
 \label{eq:analytic}
\end{equation}
The vacuum is annihilated. Dividing \eqref{eq:analytic} by $n!$ shows that
every finite linear combination is an analytic vector of positive radius.
Nelson's analytic-vector theorem \cite{Nelson} makes $H_0$ essentially
self-adjoint. Write $H_*=\overline H_0$. Inequality \eqref{eq:gap} holds
as an expectation inequality on this core, by summing the local positive
forms. Graph-norm approximation extends the lower bound by the
\emph{bounded} projection $I-\ket{\Omega}\langle\Omega\rvert$ to the
domain of the closure. Thus $0$ is simple and $\spect(H_*)\setminus\{0\}
\subset[1,\infty)$. This does not classify ground states in inequivalent
representations. The measure $\nu_{\vac}$ is now the spectral measure
of $H_*$ in $s_o$. Its moment $m_{2n}^{\vac}$ is $\|H_*^n s_o\|^2$.

\microhead{Trace Hilbert space}
On the Hilbert completion of local operators with inner product
$\langle B,C\rangle_\tau=\tau(B^*C)$, let $\Li_0 B=\delta_* B$.
Trace cyclicity makes $\Li_0$ symmetric on the dense invariant local
algebra. For $B$ supported on $m\ge1$ vertices, the counting argument
behind \eqref{eq:analytic}, this time using $\|[K_e,C]\|\le12\|C\|$,
gives
\[
 \|\Li_0^n B\|_{2,\av}\le\|\delta_*^n B\|
 \le (12\Delta)^n\frac{(m+n-1)!}{(m-1)!}\|B\|.
\]
The same criterion gives a self-adjoint closure $\Li$. Its spectral measure
in $X_o$, of normalized trace norm one, defines $\nu_{\av}$. In particular
\begin{equation}
 m_{2n}^{\av}=\|\Li^n X_o\|_{2,\av}^2
             =\tau\big((\delta_*^n X_o)^*\delta_*^n X_o\big).
 \label{eq:thermo}
\end{equation}
Taking adjoints on the core defines an antiunitary involution on this
space. It fixes $X_o$ and sends $\Li$ to $-\Li$, proving the claimed
symmetry.

Use a finite induced subgraph $\Lambda$ with free boundary: only edges
with both endpoints in $\Lambda$ enter $H_{*,\Lambda}$. If
$B(o,n)\subseteq\Lambda$, no step in a contributing word of length $n$
can use an omitted edge. Thus $H_*^n s_o$ and $\delta_*^n X_o$ agree
with the finite-volume vector and operator after tensoring outside
$\Lambda$ with the vacuum and the identity, respectively. These
embeddings preserve the two norms.
More generally each fixed moment of the spectral measures stabilizes.
There is no assumption that the infinite Hamiltonian is bounded.
If one defines the measures as weak limits, the uniform second-moment
bound gives tightness along the exhaustion, and the bounds at higher
orders give uniform integrability of each fixed power. Each limit has the
moments just constructed. Uniqueness follows, for instance, from
Carleman's criterion: \eqref{eq:upper} gives
$m_{2n}^{1/(2n)}\le12\Delta (n!)^{1/n}\le12\Delta n$, so the required
reciprocal sum diverges. In contrast, a fixed finite graph has bounded
spectral support and cannot satisfy an unbounded-energy lower tail.

\microhead{Analyticity and other norms}
For a rooted graph define
$\rho=\limsup_{n\to\infty}(\W(n)/n!)^{1/n}$. It is finite by
\eqref{eq:upper}. If $\rho=0$, the commutator Taylor series of any
root observable for any bounded edge interaction converges in operator
norm on the entire complex plane. When $\rho>0$,
\eqref{eq:vacbound}--\eqref{eq:hsbound} and the power-series radius formula
give a nonzero finite radius for the witness in both operator norm and
normalized trace Hilbert space. These are statements about a Taylor series
at zero, not about a singularity of real-time dynamics.
For any qubit edge interaction and any $A$ supported at the single root $o$,
the Pauli triangle inequality and \eqref{eq:spar} give
$\|\delta^n A\|\le\sqrt{Q_n}\|\delta^n A\|_{2,\av}$.
Writing $B=\delta^n A$, one has $\|B\|_{2,\av}^2\le\|B\|\|B\|_{1,\av}$,
so $\|B\|\le Q_n\|B\|_{1,\av}$ as well. By monotonicity this compares all normalized Schatten norms
$1\le p\le\infty$ at a cost at most exponential in $n$. It does not
identify their precise Taylor radii. For the witness the same
entire-versus-finite distinction holds for the scalar autocorrelation
$\langle X_o,e^{it\Li}X_o\rangle_\tau$: symmetry removes the odd terms,
and the absolute even coefficient is $\|\Li^n X_o\|_{2,\av}^2/(2n)!$.
Indeed $(n!^2/(2n)!)^{1/(2n)}\to 1/2$, so taking coefficient roots
changes the limsup for the trace-vector series by a fixed factor.

\section{Counting on the degree-three hierarchy}\label{sec:count}

On $D_d$ the sequence of types along a length-$R$ geodesic starting at $o$ is specified
by the positions of the downward type changes. There can be at most
$d-1$ changes, and every choice allowed by this constraint describes
exactly one path. Consequently
\begin{equation}
 |\partial B(o,R)|=\sum_{j=0}^{d-1}\binom{R}{j},\qquad
 |B(o,R)|=\sum_{i=1}^{d}\binom{R+1}{i}. \label{eq:volume}
\end{equation}
Here $\partial B(o,R)$ denotes the sphere, and a binomial coefficient
above range is zero. The second identity follows by summing the first
over radii. For fixed $d$ the leading ball growth is $R^d/d!$.

\subsection{First uses, repeated edges and a larger comparison tree}
For a rooted tree $T$ write $\phi_T(j)$ for the number of admissible
histories of $j$ distinct edges, with $\phi_T(0)=1$. Define
\[
 H_T(z)=\sum_{j\ge0}\phi_T(j)\frac{z^j}{j!},\qquad
 F_T(z)=1+\int_0^z H_T(t)\,dt .
\]
These identities may all be read as identities of formal series.
Every admissible word determines its distinct edges in first-use order
and the partition of $\{1,\ldots,n\}$ into their occurrence sets.
Conversely, order the blocks of any such partition by least element,
assign a first-use history to the blocks in this order, and read the edge
in each position. Introducing an edge is legal because all its predecessors
have appeared; repeating one is always legal. This gives the Stirling
transform of \cite{AD}:
\begin{equation}
 W_T(n)=\sum_{j=0}^{n}\genfrac{\{}{\}}{0pt}{}{n}{j}\phi_T(j),\qquad
 \sum_{n\ge0}W_T(n)\frac{z^n}{n!}=H_T(e^z-1).
 \label{eq:stir}
\end{equation}

If the child subtrees of the root are $T_1,\ldots,T_k$, each branch
contributes either nothing or the edge to its child followed by a
history rooted at that child. Its series is $F_{T_i}$. Interleaving
the branch histories gives the multinomial coefficient for their lengths,
precisely the product rule for exponential generating functions:
$H_T=\prod_{i=1}^k F_{T_i}$. For $D_d$, denoting $F_{D_d}$ by $F_d$, one
gets
\begin{equation}
 F_1=e^z,\qquad F'_d=F_dF_{d-1},\quad F_d(0)=1\quad(d\ge2).
 \label{eq:pruned}
\end{equation}
Thus $F_d=\exp(\int_0^z F_{d-1}(t)\,dt)$ for $d\ge2$.
In particular, $H_{D_1}(e^z-1)=\exp(e^z-1)$, the Bell series for the ray.
The word series on the other $D_d$ is $F_d'(e^z-1)$, not an unrestricted
iteration of the Bell series.

For a simple upper estimate, enlarge $D_d$ to the tree $C_d$ in which a
vertex of type $k$ has one child of \emph{each} type from $1$ through $k$.
The root has type $d$, and pruning all children except the same-type and
next-lower-type ones recovers $D_d$. Write $A_d=F_{C_d}$. The branch rule
now gives $A_1=e^z$ and $A_d'=\prod_{k=1}^d A_k$, whence for $d\ge2$,
\begin{equation}
 (\log A_d)'=A_{d-1}',\qquad A_d=\exp(A_{d-1}-1).
 \label{eq:bell}
\end{equation}
In particular $A_k(e^z-1)=A_{k+1}(z)$ by induction. Combining this
identity with \eqref{eq:stir}, the word series of $C_d$ is
$\prod_{k=2}^{d+1} A_k(z)$. Its coefficients are bounded below by those
of $A_{d+1}$ and above by those of $A_{d+1}'$, since all factors have
nonnegative coefficients and constant term one. If
$a_{d+1}(n)=n![z^n]A_{d+1}(z)$, then
\begin{equation}
 a_{d+1}(n)\le W_{C_d}(n)\le a_{d+1}(n+1). \label{eq:comparison}
\end{equation}
Under the convention that ordinary Bell numbers have order one,
$a_{d+1}(n)$ are the order-$d$ Bell numbers. This follows directly from
their iterated partition series \eqref{eq:bell}.
For fixed $d$, the higher-order Bell estimate
\cite[Thm.~5.7]{CMM} applies: its first regime
$d\le\log^*_e n-1$ holds eventually for every fixed $d$. It gives
$a_{d+1}(n)^{1/n}\asymp_d n/L_d(n)$ as $n\to\infty$.
Replacing $n$ by $n+1$ and taking the $n$th root leaves the upper
order unchanged, since $((n+1)/L_d(n+1))^{1/n}\to1$.
The inclusion of rooted trees thus proves
\begin{equation}
 W_{D_d}(n)^{1/n}\le W_{C_d}(n)^{1/n}\le C_d'\,n/L_d(n)
 \label{eq:bellupper}
\end{equation}
for all sufficiently large $n$. Only $C_d$ has the iterated-exponential
recursion \eqref{eq:bell} at every depth. Its degree bound increases with
$d$, which is why the lower bound must be proved on $D_d$ itself.

\subsection{A small hook product on the pruned tree}
For a finite subtree $T$ rooted at $o$, denote by $s_v$ the number of
vertices of $T$ descending from $v$, with $v$ included.
\begin{lemma}\label{lem:hook}
At each fixed depth $d$, for every sufficiently large integer $m$ there
is a subtree of $D_d$ containing $o$ with exactly $m$ vertices and
\[
 \sum_{v\in T}\log s_v\le C_d''\,mL_d(m).
\]
\end{lemma}
\begin{proof}
For $d=1$, take the first $m$ vertices of the ray. The product of their
hooks is $m!$, and $\log(m!)\le m\log m$. Suppose the lemma holds at
depth $d-1$. For large $m$ choose
\[
 a=\lfloor(\log m)^2\rfloor,\qquad b=\lfloor m/(a+1)\rfloor,\qquad
 r=m-b(a+1),\quad 0\le r\le a.
\]
Follow the type-$d$ spine for $b+r$ vertices starting at $o$. At each
of its first $b$ vertices attach, via the type-$(d-1)$ child, the
inductively supplied $a$-vertex tree. The teeth are disjoint, and there
are $(b+r)+ba=m$ vertices. Descendants inside a tooth are unchanged.
Bounding each spine hook by $m$, the sum of log hooks is at most
\[
 C_{d-1}''\,baL_{d-1}(a)+(b+r)\log m.
\]
Here $a$ eventually exceeds the induction threshold, $ba\le m$, and
$L_{d-1}(a)=O_d(L_d(m))$: for $d=2$ the first log is asymptotic to
$2\log\log m$, and further fixed logarithms preserve the requisite
upper comparison. Finally $(b+r)\log m=O(m/\log m+(\log m)^3)$.
The claimed bound follows.
\end{proof}

For $j=m-1$, the number of growth histories using exactly the edges of
a fixed rooted tree $T$ is
\begin{equation}
 \frac{j!}{\prod_{v\ne o}s_v}. \label{eq:hooks}
\end{equation}
This is the rooted-tree history formula \cite[Lem.~6.2]{Bouch}.
Indeed order the nonroot vertices by their time of discovery. The resulting
orders are precisely those respecting the ancestor relation. If the
branches have $t_1,\ldots,t_k$ vertices, their post-root orders can be
shuffled in $j!/\prod_i t_i!$ ways. Within branch $i$ its own root comes
first, and applying the same rule there gives
$(t_i-1)!$ divided by the hooks strictly below that branch root.
The remaining factor $1/t_i$ supplies the hook of the branch root.
Induction proves \eqref{eq:hooks}, including the empty branch case.
Figure~\ref{fig:hooks} illustrates the product for one finite subtree.
\par\smallskip\noindent\begin{minipage}{\linewidth}
\captionsetup{type=figure}\centering
\includegraphics[width=.86\linewidth]{figures/hook-example.pdf}
\caption{Hook sizes $s_v$ on a ten-vertex subtree of $D_2$. Three two-vertex
teeth attach to a four-vertex spine. The root hook $10$ is excluded from
\eqref{eq:hooks}; the nine edges therefore have
$9!/(7\cdot4\cdot2^3)=1{,}620$ admissible first-use orders.
This small example illustrates the product, not the asymptotic choice of tooth size.}
\label{fig:hooks}
\end{minipage}\par\smallskip

Using the single subtree of Lemma~\ref{lem:hook} gives
\begin{equation}
 \phi_{D_d}(j)\ge j!\exp[-C jL_d(j)] \label{eq:distinct}
\end{equation}
at large $j$, with $C$ depending on $d$.

Extend each distinct-edge history of length $j$ by $n-j$ unrestricted
choices among its $j$ already used edges. The prefix and suffix are
recoverable from the resulting word, hence
$W_{D_d}(n)\ge\phi_{D_d}(j)j^{\,n-j}$. Take
$j=\lfloor n/L_d(n)\rfloor$. At fixed $d$, $j$ tends to infinity and
$1\le j\le n$. Since $\log(j!)\ge j\log j-j$, \eqref{eq:distinct} gives
\[
 \log W_{D_d}(n)\ge n\log j-j-CjL_d(j)\ge n\log j-O_d(n).
\]
Here $L_d(j)\le L_d(n)$ eventually, so the construction pays only an
exponential-in-$n$ factor. Combining this with \eqref{eq:bellupper},
\begin{equation}
 W_{D_d}(n)^{1/n}\asymp_d \frac{n}{L_d(n)}. \label{eq:wordscale}
\end{equation}
This lower bound counts length $n$ on the original degree-three graph;
no subdivision or change of the moment order is required.

\section{From words to integrated tails}\label{sec:tail}

\begin{proof}[Proof of Theorem~\ref{th:hierarchy}]
The graph $D_d$ has maximal degree at most three, including the boundary
case $d=1$ when it is a ray. Theorem~\ref{th:witness} supplies the uniform
gap bound and two-sided comparisons for both $\|H_*^n s_o\|$ and
$\|\delta_*^n X_o\|_{2,\av}$. Each is the square root of the corresponding
$2n$th moment. Equation~\eqref{eq:wordscale} proves \eqref{eq:mainmoment}.

Fix $d$ and one of the measures. Write $g(x)=x/L_d(x)$ and
$T(E)=\nu(\{|\lambda|\ge E\})$. There exist $b\ge a>0$ such that for
every sufficiently large integer $n$,
\[
 a g(n)\le m_{2n}^{1/(2n)}\le b g(n).
\]
For a fixed constant $\kappa>0$ and
$n=\lfloor\kappa E L_d(E)\rfloor$ we have
\begin{equation}
 g(n)/E\longrightarrow\kappa . \label{eq:inverse}
\end{equation}
Indeed $\log n=\log E+o(\log E)$ and successive fixed logarithms give
$L_d(n)/L_d(E)\to1$. With $\kappa$ chosen small enough, $bg(n)\le E/2$
for large $E$. Markov's inequality gives
$T(E)\le m_{2n}/E^{2n}\le 2^{-2n}$.

For the other direction, let $Y=|\lambda|^{2n}$ and take the threshold
$\mathbb E Y/2$. By Cauchy--Schwarz on its upper level set, or the
Paley--Zygmund inequality,
\[
 \Pr(Y\ge m_{2n}/2)\ge
 \frac{m_{2n}^2}{4m_{4n}}
 \ge \frac14\left(\frac{a g(n)}{b g(2n)}\right)^{4n}
 \ge e^{-C n}.
\]
The last inequality uses $g(2n)/g(n)\to 2$. Now choose $\kappa$
large enough that $2^{-1/(2n)}a g(n)\ge E$ for large $E$, again by
\eqref{eq:inverse}. Then $Y\ge m_{2n}/2$ implies $|\lambda|\ge E$.
This yields $T(E)\ge e^{-C n}$, with $n=O_d(E L_d(E))$, giving
\eqref{eq:maintail}. For $\nu_{\vac}$ the absolute-value event is
just $[E,\infty)$.
\end{proof}

At every fixed depth the root operator evolution is entire for all bounded
edge interactions, since \eqref{eq:wordscale} makes
$(W_{D_d}(n)/n!)^{1/n}$ tend to zero. The different tail orders thus
distinguish graphs within the entire class. They concern integrated mass
only. They neither require a density nor specify an exponential rate
constant. In particular the argument does not give individual Lanczos
coefficients or a transport law. Even within the witness, \eqref{eq:gap}
limits the mean occupation after a seed flip: for real-time evolution
of $s_o$, energy conservation and $N\le H_*$ bound it by
$\langle s_o,H_*s_o\rangle=2\deg(o)$. In infinite volume the same
inequality holds in the form sense by bounding finite partial
occupation sums on the core and increasing them to $N$.
The geometry and interaction have been chosen explicitly. The results do not
assert this hierarchy for a homogeneous Ising model, for a typical spin
Hamiltonian, or at a general positive inverse temperature.

\microhead{Finite checks}
Direct enumeration on the radius-eight ball of $D_3$ gives, starting at
order zero,
\[
 1,\quad 2,\quad 8,\quad 43,\quad 288,\quad 2295,\quad
 21127,\quad 220106,\quad 2555864.
\]
One way to reproduce these numbers is to initialize $u_0(\{o\})=1$
and all other entries to zero. Each entry $u_i(S)$ contributes its
multiplicity once to $u_{i+1}(S\cup e)$ for each $e$ meeting $S$;
summing the entries gives $W(i+1)$. This recursion agrees through order
eight with the coefficients in \eqref{eq:stir} and \eqref{eq:pruned}
for $1\le d\le5$. Figure~\ref{fig:words} resolves the order-eight count
on $D_3$ by the number of distinct edges. For the tracial check, let $b_P$ be the integer
Pauli coefficients of $i^{-n}\delta_*^n X_o$. For each $1\le n\le8$ the
exact counts satisfied the squared lower bound in \eqref{eq:hsbound},
$\W(n)^2\le4(8\Delta^2)^n\sum_P |b_P|^2$, on all 73 rooted connected
simple graph classes of two through five vertices and four larger examples.
Separately, the same sum of squares agreed with the normalized squared
Hilbert--Schmidt norm from dense matrix commutators to relative tolerance
$2\times10^{-12}$ in all 616 comparisons.
No extrapolation from finite order enters the asymptotic estimates.

\begin{figure}[!ht]
\centering
\includegraphics[width=.94\linewidth]{figures/word-counts.pdf}
\caption{Exact counts of length-eight admissible words at the root of $D_3$.
The bar for $j$ distinct edges is the number of first-use histories
$\phi_{D_3}(j)$ times the Stirling number of the second kind
$\genfrac{\{}{\}}{0pt}{}{8}{j}$.
The darker bar marks the largest class ($j=6$).
The total is $W_{D_3}(8)=2{,}555{,}864$. These are finite word counts, not spectral data or fits.}
\label{fig:words}
\end{figure}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.

Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\bibitem{AKL}
I.~Arad, T.~Kuwahara and Z.~Landau,
Connecting global and local energy distributions in quantum spin models on
a lattice. \arxiv{1406.3898}.

\bibitem{AD}
A.~Avdoshkin and A.~Dymarsky, Euclidean operator growth and quantum chaos.
\emph{Phys.\ Rev.\ Research} \textbf{2}, 043234 (2020).
\arxiv{1911.09672}.

\bibitem{Bouch}
G.~Bouch, Complex-time singularity and locality estimates for quantum lattice
systems. \emph{J.\ Math.\ Phys.} \textbf{56}, 123303 (2015).
\arxiv{1011.1875}.

\bibitem{Cao}
X.~Cao, A statistical mechanism for operator growth.
\emph{J.\ Phys.\ A: Math.\ Theor.} \textbf{54}, 144001 (2021).
\arxiv{2012.06544}.

\bibitem{CaoQ}
X.~Cao, Quantum quenches that resemble operator growth.
\arxiv{2605.23874v3} (2026).

\bibitem{CMM}
C.~Carlson, Y.~Makarychev and R.~Mosenzon,
Hardness of approximation for shortest path with vector costs.
\arxiv{2510.21058v1} (2025), Secs.~5.1 and 9.

\bibitem{Nelson}
E.~Nelson, Analytic vectors. \emph{Ann.\ of Math.} (2) \textbf{70},
572--615 (1959). \href{https://doi.org/10.2307/1970331}{doi:10.2307/1970331}.

\bibitem{WGS}
A.~Wei{\ss}e, R.~Gerstner and J.~Sirker, Operator growth in disordered
spin chains: indications for the absence of many-body localization.
\arxiv{2401.08031}.

\bibitem{Tasaki}
H.~Tasaki, Trees that can be grown in ``too many'' ways: Bouch's construction
and a bound for every size. \arxiv{2412.16912v4} (2026).

\bibitem{FHN}
M.~Fuchs, H.-K.~Hwang and R.~Neininger, Profiles of random trees: Limit
theorems for random recursive trees and binary search trees.
\href{https://web.math.nccu.edu.tw/mfuchs/profile_of_random_recursive_trees.pdf}{Author manuscript}, Fig.~2.

\bibitem{ChenMa}
X.~Chen and H.~Ma, Atypical decay rates for atypical heights in random
recursive trees. \arxiv{2604.20139v2} (2026).

\bibitem{Elmatad}
Y.~S.~Elmatad, R.~L.~Jack, J.~P.~Garrahan and D.~Chandler,
Finite-temperature critical point of a glass transition. \emph{Proc.\ Natl.\
Acad.\ Sci.\ USA} \textbf{107}, 12793 (2010). \arxiv{1003.3161}.

\bibitem{BG}
M.~C.~Ba\~nuls and J.~P.~Garrahan, Using matrix product states to study
the dynamical large deviations of kinetically constrained models.
\emph{Phys.\ Rev.\ Lett.} \textbf{123}, 200601 (2019). \arxiv{1903.01570}.
\end{thebibliography}
\end{document}